\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\definecolor{semiRed}{HTML}{D93B32}
\definecolor{semiBlue}{HTML}{2C7FB8}
\definecolor{semiGreen}{HTML}{2F9E44}
\definecolor{roomA}{HTML}{DCEBFA}
\definecolor{roomW}{HTML}{FAF0BE}
\definecolor{roomK}{HTML}{FBE0CC}
\definecolor{roomG}{HTML}{D9EDC8}

\newtheorem{definition}{Definition}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}{Theorem}

\newtheorem{remark}{Remark}

\newcommand{\Eq}{\operatorname{Eq}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}

\renewenvironment{abstract}{%
  \small
  \begin{quotation}\noindent\textsc{Abstract.}\ }%
 {\end{quotation}}

\title{{\small\normalfont\textsc{Version 2.0}}\\[0.45em]
Semidoku: Enriching Logic-Grid Puzzles\\with Finite Transformation Semigroups}
\author{Poyi Liu\\
\href{mailto:pybentz@duck.com}{\texttt{pybentz@duck.com}}}
\date{\today}
\begin{document}

\maketitle

\begin{abstract}
Classic logic grid puzzles and Latin-square placement games rely on spatial inequalities, neighbourhood relations, and static set-membership clues. Meanwhile, when abstract algebra enters recreational mathematics, it almost always enters through groups: permutations on Rubik-style twisty puzzles, modular arithmetic, or symmetry operations where every move has an inverse. Yet everyday physical processes (shutting a revolving bookcase, sliding down a laundry chute, or slipping through a one-way cat flap) are frequently \emph{irreversible} and fail to commute. This article introduces \emph{Semidoku}, an algebraic variant of the bilingual floor-plan logic puzzle series \emph{Bentzdoku}, in the spirit of room-deduction games such as \emph{Murdoku} and \emph{Cluedo}. In a base Bentzdoku puzzle, players place figures on an obstructed rook-placement grid using spatial and furniture clues; Semidoku extends this substrate by coupling the rooms to a finite transformation semigroup generated by one-way room-transfer ``mechanisms.'' We formalize the two-layer model, prove that an $m$-room directed chain of elementary mechanisms generates the non-identity subsemigroup of the Catalan monoid $\mathcal{C}_m^+$ (of exact order $C_m - 1$, $\mathcal{J}$-trivial, with $2^{m-1}-1$ idempotents and a unique synchronizing zero element), classify the clue idioms that turn semigroup invariants into crisp deductions without requiring algebraic prerequisites, and walk through the flagship $4 \times 4$ puzzle \emph{Poyi's Tabby and the Rollmops}. We conclude with puzzle-design heuristics, pedagogical reflections on smuggling semigroup theory into casual play, and open combinatorial problems for richer mechanism graphs.
\end{abstract}

\section{Introduction}

In recreational mathematics, algebra is overwhelmingly synonymous with \emph{group theory}. Permutation puzzles from the 15-puzzle (popularized by Sam Loyd's 14--15 swap challenge) to Ern\H{o} Rubik's cube owe their mathematical structure to invertible generators: every twist can be undone, every state transition is bijective, and commutators measure how far two sequences fail to commute while preserving every piece count.

\emph{Semigroup theory} drops inverses~\cite{Howie1995}. A semigroup $(S,\cdot)$ only requires closure and associativity. In concrete terms, a finite \emph{transformation semigroup} consists of functions from a finite set $X$ into itself that need be neither injective nor surjective~\cite{GanyushkinMazorchuk2009}. Information can merge and vanish: two distinct starting states may collapse into the same destination, and once a state lands in an absorbing sink, no subsequent action can recover where it came from.

This asymmetry turns out to be a natural engine for deduction puzzles. To set the stage, we begin with \emph{Bentzdoku}~\cite{Bentzdoku}, a bilingual (German/English) web-based suite of family-themed floor-plan logic puzzles created by the author. Readers familiar with room-deduction games such as \emph{Murdoku}~\cite{Garand2025} or \emph{Cluedo} will recognize the core setting, adapted here from crime mysteries to lighthearted household stories. In a standard Bentzdoku puzzle (such as the opening spatial cases of the series), an $n \times n$ architectural floor plan is partitioned into named rooms containing blocked furniture squares (desks, shelves, tables, plants) as well as playable spots (chairs, rugs, benches). A cast of $n$ figures drawn from family life (people, pets, and household objects) must be placed on the open squares with exactly one figure per row and per column, turning valid boards into a constrained subset of $n \times n$ permutation matrices governed by relative-position, adjacency, and furniture clues.

To extend that initial batch of purely spatial Bentzdoku puzzles with genuine non-invertible algebra while keeping the same household setting, the author introduced \emph{Semidoku}. Originally, the author sought a rule that could transition a character from one square or space to another (having in mind how three-dimensional chess moves pieces across spaces) and even considered building two stacked two-dimensional floors to house those transformations. However, tracking figures across two floors imposes a much steeper learning curve on players than working with transformation semigroups on a single board. Through finite transformation semigroups~\cite{AraujoBentzCameron2013,AraujoBentzCameronRoyleSchaefer2016}, studied extensively in Bentz's work on synchronization and partitions, the author found an algebraic realization close to what she had in mind: three whimsical one-way household transfer mechanisms (such as a cat flap, a laundry chute, and a revolving bookcase) acting on one compact floor plan, each moving anyone inside a designated trigger room into a target room while leaving everyone elsewhere untouched.

Rather than telling players directly which room a character occupies, an in-story note describes the behaviour of \emph{paths}, or composed mechanism sequences, starting from each character's room. Players do not need to know the word ``semigroup'' or ``idempotent'': they simply trace concrete room-by-room transition tables with pen and paper. Behind the scenes, however, every clue exploits genuinely semigroup-theoretic phenomena (non-commutativity witnesses, equalizer loci, absorbing sinks, and synchronizing words) that have no counterpart in purely permutation-based puzzles.

\paragraph{Contributions and roadmap.}
Section~\ref{sec:history} situates Semidoku at the intersection of combinatorial logic-grid puzzles and finite transformation semigroups. Section~\ref{sec:substrate} formalizes the underlying spatial Bentzdoku grid as an obstructed rook-placement problem. Section~\ref{sec:semigroup} models Semidoku's house mechanisms as generators of a finite transformation semigroup, establishing that a linear chain of $m$ rooms produces the Catalan semigroup $S_m = \mathcal{C}_m^+ \setminus \{\id\}$ of size $C_m - 1$ and deriving its non-commutativity, idempotent, and synchronizing properties. Section~\ref{sec:clues} maps these algebraic invariants to story clues, followed by a complete worked solution of the $4 \times 4$ puzzle \emph{Poyi's Tabby and the Rollmops} and a summary of all four Semidoku cases built on top of Bentzdoku. Sections~\ref{sec:design}, \ref{sec:pedagogy}, and~\ref{sec:open} discuss puzzle engineering, classroom outreach, and open questions.

\section{Historical Background}\label{sec:history}

Semidoku sits at the meeting point of two historical traditions that developed largely in isolation: combinatorial placement grids on the recreational side, and finite non-invertible transformation semigroups on the algebraic side.

The spatial substrate descends from Leonhard Euler's 1782 memoir on orthogonal Latin squares~\cite{Euler1782}, which introduced Latin squares (arrangements of $n$ symbols in an $n \times n$ array without row or column repetitions) and asked when two of order $n$ can be superimposed so that every ordered pair of symbols occurs once. Nearly two centuries later, architect Howard Garns adapted that Latin-square condition with regional box constraints in \emph{Number Place} (published in \emph{Dell Pencil Puzzles and Word Games} in 1979 and popularized internationally as \emph{Sudoku} in the 1980s). In parallel, narrative deduction games translated grid-elimination logic into physical spaces and floor plans, from Anthony Pratt's murder-mystery board game \emph{Cluedo} (1949) to pencil-and-paper logic grids and recent room-placement puzzles such as \emph{Murdoku}~\cite{Garand2025} and \emph{Bentzdoku}~\cite{Bentzdoku}.

Algebraically, however, mathematical puzzles overwhelmingly remained tied to \emph{groups}. As the 15-puzzle craze began sweeping North America and Europe in 1879--1880, William Woolsey Johnson and William E.~Story proved in their 1879 note~\cite{JohnsonStory1879} that solvable sliding configurations (with the blank in its home corner) are governed by the parity of permutations in the alternating group $A_{15}$, setting a paradigm that culminated a century later in Ern\H{o} Rubik's cube. Abstract semigroup theory emerged along a separate path, starting with Anton Suschkewitsch's 1928 structure theorem for finite simple semigroups without inverses~\cite{Suschkewitsch1928} and maturing mid-century through Rees matrix semigroups, Green's relations~\cite{Howie1995}, finite-automaton synchronization~\cite{Cerny1964,Volkov2008}, and combinatorial analyses of order-preserving transformation monoids~\cite{Higgins1993,Solomon1996,GanyushkinMazorchuk2009}. Yet despite deep work on how permutations combine with non-invertible transformations~\cite{AraujoBentzCameron2013,AraujoBentzCameronRoyleSchaefer2016}, irreversible transformation semigroups rarely entered everyday logic puzzles. Semidoku bridges those two histories by attaching a simple one-way transition semigroup directly to a classical rook-placement floor plan.

\section{The Spatial Logic-Grid Substrate}\label{sec:substrate}

Before adding algebra, we fix the combinatorial board used in the purely spatial Bentzdoku puzzles (Cases~1--7 of the suite).

\begin{definition}[Bentzdoku Board]
A \emph{Bentzdoku board} of order $n \ge 1$ is a tuple $([n]^2, \mathcal{R}, \rho, \mathcal{B}, P)$, where:
\begin{enumerate}[label=(\roman*)]
  \item $[n]^2 = \{1,\dots,n\} \times \{1,\dots,n\}$ is an $n \times n$ grid indexed by row $r$ (north to south) and column $c$ (west to east);
  \item $\mathcal{R} = \{R_1,\dots,R_m\}$ is a finite set of rooms, with a surjection $\rho : [n]^2 \to \mathcal{R}$ whose fibers partition the grid into contiguous polyominoes (typically rectangles);
  \item $\mathcal{B} \subset [n]^2$ is the set of blocked furniture squares (e.g., desks, shelves, tables, plants), leaving the valid set $\mathcal{V} = [n]^2 \setminus \mathcal{B}$;
  \item $P = \{p_1,\dots,p_n\}$ is the set of $n$ figures (people, pets, or target objects).
\end{enumerate}
\end{definition}

A \emph{valid placement} is an injection $\pi : P \to \mathcal{V}$, written $p \mapsto (r_p, c_p)$, such that the row projection $p \mapsto r_p$ and column projection $p \mapsto c_p$ are both bijections $P \to [n]$. Equivalently, the occupied coordinates form a non-attacking rook placement on $\mathcal{V}$, corresponding to a permutation $\sigma \in \Sigma_n$ with $(i, \sigma(i)) \in \mathcal{V}$ for every row $i \in [n]$ together with a bijection assigning figures to rows.

Spatial clues constrain $(r_p, c_p)$ directly: ``farther west'' requires $c_p < c_q$, ``directly adjacent'' enforces $|r_p - r_q| + |c_p - c_q| = 1$, and furniture clues restrict a figure's square type (e.g., chair, rug, or bench). Crucially, each figure $p \in P$ occupies a well-defined \emph{room} $\rho(p) := \rho(r_p, c_p) \in \mathcal{R}$. Semidoku augments these spatial constraints with algebraic clues targeting $\rho(p)$.

\section{House Mechanisms as Transformation Semigroups}\label{sec:semigroup}

Let $\mathcal{T}(\mathcal{R})$ denote the full transformation monoid of all maps $\mathcal{R} \to \mathcal{R}$. In order to match natural-language phrasing, where ``Green, then Blue'' means applying Green first and Blue second, we adopt \textbf{right-action composition}: for $r \in \mathcal{R}$ and $u, v \in \mathcal{T}(\mathcal{R})$,
\[
  r \cdot (uv) = (r \cdot u) \cdot v.
\]

\begin{definition}[Elementary Room Mechanism]
For distinct rooms $a, b \in \mathcal{R}$, the \emph{elementary mechanism} $\tau_{a \to b} \in \mathcal{T}(\mathcal{R})$ is the map
\[
  r \cdot \tau_{a \to b} =
  \begin{cases}
    b & \text{if } r = a,\\
    r & \text{otherwise.}
  \end{cases}
\]
Given a finite generator set $\Gamma = \{g_1,\dots,g_k\}$ of mechanisms, a \emph{path} is a non-empty word $w = g_{i_1} g_{i_2} \cdots g_{i_\ell} \in \Gamma^+$. Two paths represent the same element of the generated \emph{transformation semigroup} $S = \langle \Gamma \rangle \subseteq \mathcal{T}(\mathcal{R})$ whenever they induce the same room-to-room function on $\mathcal{R}$.
\end{definition}

Every Bentzdoku Semidoku case so far installs three mechanisms along a directed linear chain of $m = 4$ rooms:
\[
  R_1 \xrightarrow{\;g_1\;} R_2 \xrightarrow{\;g_2\;} R_3 \xrightarrow{\;g_3\;} R_4,
\]
where $g_i = \tau_{R_i \to R_{i+1}}$ for $i \in \{1,\dots,m-1\}$. Notice what happens immediately when someone enters $R_i$: applying $g_i$ merges $R_i$ and $R_{i+1}$ onto $R_{i+1}$, so $g_i$ has rank $|\im(g_i)| = m - 1 < m$. Every generator is non-invertible, and $R_m$ is a global sink fixed by all generators.

Although a chain of $m$ states appears elementary, the semigroup it generates is surprisingly rich and admits an exact classical identification.

\begin{theorem}[Identification with the Catalan Semigroup]\label{thm:catalan}
For any integer $m \ge 2$, identify $\mathcal{R}$ with $[m] = \{1 < 2 < \dots < m\}$ along the chain $g_i = \tau_{i \to i+1}$ ($1 \le i \le m-1$). Let $S_m = \langle g_1,\dots,g_{m-1}\rangle$ and $M_m = S_m \cup \{\id\}$. Then:
\begin{enumerate}[label=(\arabic*)]
  \item $M_m$ equals the extensive \emph{Catalan monoid} $\mathcal{C}_m^+$ of all order-preserving, extensive transformations of $[m]$ (dual via conjugation by the order-reversing involution $x \mapsto m+1-x$ to the order-decreasing Catalan monoid studied by Higgins~\cite{Higgins1993}; see also Solomon~\cite{Solomon1996} for the extensive local-endomorphism formulation on trees):
  \[
    \mathcal{C}_m^+ = \{\, f : [m] \to [m] \mid x \le y \implies f(x) \le f(y),\text{ and } f(x) \ge x \text{ for all } x \in [m] \,\}.
  \]
  \item $|M_m| = C_m = \frac{1}{m+1}\binom{2m}{m}$ is the $m$-th Catalan number, so $|S_m| = C_m - 1$. In particular, for $m = 4$ rooms, $|S_4| = C_4 - 1 = 13$.
  \item $S_m$ is $\mathcal{J}$-trivial (and hence aperiodic/group-free), and every $f \in S_m$ satisfies $f^{m-1} = f^m$.
  \item The idempotents of $M_m$ are in bijection with subsets $F \subseteq [m]$ containing $m$, given by $e_F(x) = \min\{y \in F : y \ge x\}$. Thus $S_m$ contains exactly $2^{m-1} - 1$ idempotents ($7$ for $m=4$).
  \item $S_m$ has a unique zero element $z$, namely the constant map $x \cdot z = m$. The unique shortest word representing $z$ is $g_1 g_2 \cdots g_{m-1}$ of length $m - 1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Each generator $g_i = \tau_{i \to i+1}$ satisfies $x \cdot g_i \ge x$ and preserves $\le$ on $[m]$; both properties are preserved under composition, so $M_m \subseteq \mathcal{C}_m^+$. Conversely, let $f \in \mathcal{C}_m^+$ (noting $f(m) = m$ automatically). For each $x \in \{m-1, \dots, 1\}$, define the shift word $w_x = g_x g_{x+1} \cdots g_{f(x)-1}$ (empty if $f(x)=x$). We verify by downward induction from $x = m-1$ to $1$ that after applying $w_{m-1} \cdots w_{x+1}$ in right-action order, every $y > x$ sits at $f(y)$ while every $t \le x$ remains fixed at $t$. Indeed, every generator appearing in $w_x$ has trigger in $\{x,\dots,f(x)-1\}$. Hence $w_x$ fixes every $t < x$, carries $x$ step by step through $x \to x+1 \to \dots \to f(x)$, and fixes every $f(y)$ with $y > x$ because monotonicity gives $f(y) \ge f(x) > f(x)-1$. At termination, $x \cdot (w_{m-1}\cdots w_1) = f(x)$ for all $x \in [m]$, so $M_m = \mathcal{C}_m^+$.

Maps $f : [m] \to [m]$ satisfying $f(x) \ge x$ for all $x \in [m]$ and $1 \le f(1) \le f(2) \le \dots \le f(m) = m$ are in bijection with lattice paths from $(0,0)$ to $(m,m)$ using unit North and East steps and staying on or above the diagonal $y = x$, obtained by placing the $x$-th unit East step from $(x-1, f(x))$ to $(x, f(x))$ for each $x \in [m]$; there are $C_m = \frac{1}{m+1}\binom{2m}{m}$ such paths. Since every generator $g_i$ has rank $m - 1 < m$, no non-empty word in $S_m$ is surjective, so $\id \notin S_m$ and $|S_m| = C_m - 1$.

For $\mathcal{J}$-triviality, observe that for any $a, v, b \in M_m$ and any $x \in [m]$, extensiveness of $a$ gives $x \le x \cdot a$, monotonicity of $v$ gives $x \cdot v \le (x \cdot a) \cdot v$, and extensiveness of $b$ gives $x \cdot av \le (x \cdot av) \cdot b = x \cdot (avb)$. Hence $u \in M_m v M_m$ implies $x \cdot v \le x \cdot u$ for all $x \in [m]$. Since $S_m^1 = M_m$, $M_m u M_m = M_m v M_m$ forces $u = v$, proving $M_m$ and $S_m$ are $\mathcal{J}$-trivial; in a finite $\mathcal{J}$-trivial semigroup every $\mathcal{H}$-class is a singleton, so no non-trivial subgroups exist. Moreover, for any $f \in S_m$ and $x \in [m]$, the non-decreasing trajectory $x \le f(x) \le f^2(x) \le \dots$ inside $[m]$ can strictly increase at most $m-1$ times before reaching a fixed point of $f$, so $f^{m-1} = f^m$.

An element $e \in \mathcal{C}_m^+$ is idempotent if and only if $e(x) \in F := \{y \in [m] : e(y) = y\}$ for every $x$. Since $e$ is extensive and monotone, $e(m) = m$ so $m \in F$, and $e(x) \ge x$ forces $e(x) \ge \min\{y \in F : y \ge x\}$, while monotonicity relative to $y_0 = \min\{y \in F : y \ge x\}$ gives $e(x) \le e(y_0) = y_0$. Conversely, for any $F \subseteq [m]$ containing $m$, the map $e_F(x) = \min\{y \in F : y \ge x\}$ is extensive, order-preserving, and satisfies $e_F(e_F(x)) = e_F(x)$ since $e_F(x) \in F$. Hence $e = e_F$ is uniquely determined by $F \ni m$, giving $2^{m-1}$ idempotents in $M_m$ and $2^{m-1}-1$ in $S_m$.

Finally, $z(x) = m$ is clearly a two-sided zero in $S_m$ (and unique since any two zero elements $z_1, z_2$ satisfy $z_1 = z_1 z_2 = z_2$), and $g_1 g_2 \cdots g_{m-1}$ maps every $x$ to $m$ (for $x=1$ it advances step by step $1 \to 2 \to \dots \to m$; for $x > 1$ it stalls until $g_x$ triggers and then advances to $m$). Any word mapping $1$ to $m$ must contain $g_1, g_2, \dots, g_{m-1}$ in order as a subsequence, so $g_1 g_2 \cdots g_{m-1}$ is the unique word of minimum length $m-1$ representing $z$.
\end{proof}

\begin{remark}[Idempotents as Deductively Exhausted Transformations]\label{rem:idempotents}
In puzzle terms, an idempotent $e_F \in S_m$ represents an exhausted mechanism sequence: once $e_F$ is applied, repeating it produces no further room transitions anywhere on the board. More generally, for any path $u \in S_m$, the equalizer $\Eq(u, u^2) = \{x \in \mathcal{R} : x \cdot u = (x \cdot u) \cdot u\}$ isolates precisely those starting rooms whose image under $u$ is already a fixed point of $u$.
\end{remark}

From the standpoint of puzzle construction, the adjacent commutation defect of $S_m$ is equally decisive.

\begin{proposition}[Localized Non-Commutativity]\label{prop:noncomm}
For generators $g_i = \tau_{i \to i+1}$ and $g_j = \tau_{j \to j+1}$ ($1 \le i, j \le m-1$) of $S_m$:
\begin{enumerate}[label=(\alph*)]
  \item If $|i - j| \ge 2$, then $g_i g_j = g_j g_i$ everywhere on $[m]$.
  \item If $j = i + 1$ (with $1 \le i \le m-2$), then $g_i g_{i+1} \neq g_{i+1} g_i$, and the two words differ at \textbf{precisely one room}, namely $i$:
  \[
    i \cdot (g_i g_{i+1}) = i + 2 \quad\text{whereas}\quad i \cdot (g_{i+1} g_i) = i + 1,
  \]
  while $x \cdot (g_i g_{i+1}) = x \cdot (g_{i+1} g_i)$ for all $x \neq i$. Moreover, $g_i g_{i+1} g_i = g_{i+1} g_i g_{i+1} = g_i g_{i+1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(a), $|i - j| \ge 2$ ensures $\{i, i+1\} \cap \{j, j+1\} = \emptyset$, so $g_i$ and $g_j$ move disjoint elements and commute everywhere on $[m]$. For part~(b), evaluate both words on each $x \in [m]$: if $x < i$ both words fix $x$; if $x = i$, $g_i g_{i+1}$ moves $i \to i+1 \to i+2$ while $g_{i+1} g_i$ stalls on $g_{i+1}$ and then moves $i \to i+1$; if $x = i+1$, $g_i$ fixes $i+1$ and $g_{i+1}$ sends it to $i+2$ in either order; and if $x \ge i+2$, both words fix $x$. Checking the same four cases gives $g_i g_{i+1} g_i = g_{i+1} g_i g_{i+1} = g_i g_{i+1}$.
\end{proof}

Proposition~\ref{prop:noncomm} explains why adjacent non-commuting pairs act like algebraic ``laser sights'': comparing two swapped two-letter words pins down a unique room out of $m$, whereas comparing a word $u$ with a single-step extension $ug_k$ isolates the complement $\Eq(u, ug_k) = \mathcal{R} \setminus u^{-1}(k)$.

\section{Translating Algebra into Story Clues}\label{sec:clues}

In Bentzdoku, every Semidoku puzzle expresses clues in plain prose referring to paths $u, v \in S_m$ rather than algebraic symbols. Four core clue templates account for all deductions across the suite:

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{5.6cm}>{\raggedright\arraybackslash}p{4.2cm}@{}}
\toprule
\textbf{Prose Clue Template} & \textbf{Algebraic Condition on $r$} & \textbf{Geometric Filter Effect} \\
\midrule
``Path $u$ leads from $p$'s room to $Y$.'' & $r \in u^{-1}(Y) = \{x \in \mathcal{R} : x \cdot u = Y\}$ & Preimage slice ($0$ to $m$ rooms; nonempty for valid clues) \\
``$u$ and $v$ lead to the same destination.'' & $r \in \Eq(u, v) = \{x \in \mathcal{R} : x \cdot u = x \cdot v\}$ & Equalizer locus \\
``$u$ and $v$ lead to different destinations.'' & $r \in \mathcal{R} \setminus \Eq(u, v)$ & Separation / non-commuting witness \\
``$q$ is in the room where $u$ from $p$'s room lands.'' & $\rho(q) = \rho(p) \cdot u$ & Cross-figure semigroup action \\
\bottomrule
\end{tabular}
\end{center}

When coupled to the spatial grid, a single non-trivial preimage or equalizer set interacts strongly with blocked furniture squares and row/column exclusivity. In particular, note how each mechanism step drops information irreversibly: for a preimage $u^{-1}(Y)$ with $Y = R_m$ (the sink), $u^{-1}(R_m)$ grows monotonically as $u$ lengthens, culminating in $z^{-1}(R_m) = \mathcal{R}$ for the zero element $z = g_1\cdots g_{m-1}$. Conversely, if $Y = R_1$ (the source), $u^{-1}(R_1) = \{R_1\}$ if $g_1$ does not appear in $u$ and $\emptyset$ otherwise, meaning an observation about landing \emph{back} in $R_1$ acts as an instant singleton test.

\subsection{Worked Walkthrough: \texorpdfstring{\emph{Poyi's Tabby and the Rollmops} ($4 \times 4$)}{Poyi's Tabby and the Rollmops (4x4)}}

To see both layers working in tandem, consider Case~8 of the suite, \emph{Bentzdoku: Poyi's Tabby and the Rollmops}, which is the first full Semidoku puzzle built after the seven spatial Bentzdoku cases and an introductory Semidoku tutorial. Four figures (Person~A, Person~B, the Tabby, and the Rollmops) occupy a $4 \times 4$ floor plan partitioned into $2 \times 2$ quadrants: Study ($A$, top-left), Living Room ($W$, top-right), Kitchen ($K$, bottom-left), and Garden ($G$, bottom-right). Out of the 16 squares, 5 are blocked by furniture (\texttt{X}) and 11 are open (\texttt{.}), with 10 squares holding named items and 6 bare open squares as shown in Figure~\ref{fig:rollmops}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.95, every node/.style={font=\footnotesize}]
  \fill[roomA] (0,2.90) rectangle (4.80,5.80);
  \fill[roomW] (4.80,2.90) rectangle (9.60,5.80);
  \fill[roomK] (0,0) rectangle (4.80,2.90);
  \fill[roomG] (4.80,0) rectangle (9.60,2.90);

  \fill[black!10] (0,4.35) rectangle (2.40,5.80);     
  \fill[black!10] (2.40,2.90) rectangle (4.80,4.35);  
  \fill[black!10] (2.40,1.45) rectangle (4.80,2.90);  
  \fill[black!10] (7.20,1.45) rectangle (9.60,2.90);  
  \fill[black!10] (0,0) rectangle (2.40,1.45);        

  \draw[black!25, thin] (0,0) grid[xstep=2.40, ystep=1.45] (9.60,5.80);

  \draw[black!80, line width=1.4pt] (0,0) rectangle (9.60,5.80);
  \draw[black!80, line width=1.4pt] (4.80,0) -- (4.80,5.80);
  \draw[black!80, line width=1.4pt] (0,2.90) -- (9.60,2.90);

  \foreach \c/\lbl in {1/Col 1, 2/Col 2, 3/Col 3, 4/Col 4} {
    \node[black!70, font=\scriptsize\bfseries] at ({(\c-0.5)*2.40}, 6.12) {\lbl};
  }
  \foreach \r/\lbl in {1/Row 1, 2/Row 2, 3/Row 3, 4/Row 4} {
    \node[black!70, anchor=east, font=\scriptsize\bfseries] at (-0.15, {(4.5-\r)*1.45}) {\lbl};
  }

  \node[black!85, font=\scriptsize\bfseries] at (2.40, 6.52) {Study ($A$)};
  \node[black!85, font=\scriptsize\bfseries] at (7.20, 6.52) {Living Room ($W$)};
  \node[black!85, font=\scriptsize\bfseries] at (2.40, -0.35) {Kitchen ($K$)};
  \node[black!85, font=\scriptsize\bfseries] at (7.20, -0.35) {Garden ($G$)};

  \node at (1.20, 5.075) {Desk (\texttt{X})};
  \node at (3.60, 5.075) {Chair (\texttt{.})};
  \node at (6.00, 5.075) {Sofa L (\texttt{.})};
  \node at (8.40, 5.075) {Sofa R (\texttt{.})};
  \node[black!60] at (1.20, 3.625) {Open (\texttt{.})};
  \node at (3.60, 3.625) {Shelf (\texttt{X})};
  \node at (6.00, 3.625) {Rug (\texttt{.})};
  \node[black!60] at (8.40, 3.625) {Open (\texttt{.})};
  \node[black!60] at (1.20, 2.175) {Open (\texttt{.})};
  \node at (3.60, 2.175) {Table (\texttt{X})};
  \node[black!60] at (6.00, 2.175) {Open (\texttt{.})};
  \node at (8.40, 2.175) {Plant (\texttt{X})};
  \node at (1.20, 0.725) {Plant (\texttt{X})};
  \node[black!60] at (3.60, 0.725) {Open (\texttt{.})};
  \node[black!60] at (6.00, 0.725) {Open (\texttt{.})};
  \node at (8.40, 0.725) {Bench (\texttt{.})};

  \draw[-{Stealth[length=6pt]}, line width=1.6pt, semiGreen] (5.45, 4.35) -- (4.15, 4.35);
  \node[fill=white, inner sep=1.5pt, rounded corners=2pt, text=semiGreen, font=\scriptsize\bfseries] at (4.80, 4.66) {Green ($W \to A$)};

  \draw[-{Stealth[length=6pt]}, line width=1.6pt, semiBlue] (2.40, 3.45) -- (2.40, 2.35);
  \node[fill=white, inner sep=1.5pt, rounded corners=2pt, text=semiBlue, font=\scriptsize\bfseries, anchor=west] at (2.56, 2.90) {Blue ($A \to K$)};

  \draw[-{Stealth[length=6pt]}, line width=1.6pt, semiRed] (4.15, 1.45) -- (5.45, 1.45);
  \node[fill=white, inner sep=1.5pt, rounded corners=2pt, text=semiRed, font=\scriptsize\bfseries] at (4.80, 1.76) {Red ($K \to G$)};
\end{tikzpicture}
\caption{Floor plan and one-way mechanism chain for Case~8 (\emph{Poyi's Tabby and the Rollmops}). Shaded squares (\texttt{X}) are blocked by furniture; unshaded squares (\texttt{.}) are playable.}
\label{fig:rollmops}
\end{figure}

The house has three mechanisms forming the chain $W \xrightarrow{\text{Green}} A \xrightarrow{\text{Blue}} K \xrightarrow{\text{Red}} G$:
\[
  \text{Green} = \tau_{W \to A}, \qquad
  \text{Blue} = \tau_{A \to K}, \qquad
  \text{Red} = \tau_{K \to G}.
\]
In the notation of Theorem~\ref{thm:catalan}, $(R_1, R_2, R_3, R_4) = (W, A, K, G)$ and $(g_1, g_2, g_3) = (\text{Green}, \text{Blue}, \text{Red})$. All 13 elements of $S_4$ appear as compositions of these colours. Four clues determine the entire board:

\begin{enumerate}[label=\textbf{Clue \arabic*.}, leftmargin=*, itemsep=4pt]
  \item \emph{(Person~A)} ``From the room Person~A is in, \emph{Red, then Blue} and \emph{Blue, then Red} lead to different destinations.''
  \item \emph{(Rollmops)} ``The Rollmops is in the room where you end up if you start in Person~A's room and take \emph{Blue, then Red}.''
  \item \emph{(Person~B)} ``\emph{Red} leads from Person~B's room to the Garden.''
  \item \emph{(Tabby)} ``From the Tabby's room, \emph{Red} and \emph{Red, then Blue} lead to the same destination. The Tabby is farther west than the Rollmops.''
\end{enumerate}

\paragraph{Algebraic phase.}
By Proposition~\ref{prop:noncomm}(b) with $i = 2$, $g_3 g_2$ (\emph{Red, then Blue}) and $g_2 g_3$ (\emph{Blue, then Red}) agree on $W, K, G$ and differ solely on $R_2 = A$ (Study), sending $A \cdot g_3 g_2 = K$ and $A \cdot g_2 g_3 = G$:
\begin{center}
\small
\begin{tabular}{@{}lcc@{}}
\toprule
\textbf{Start Room} & \textbf{Red, then Blue ($g_3 g_2$)} & \textbf{Blue, then Red ($g_2 g_3$)} \\
\midrule
Living Room ($W$) & $W$ & $W$ \\
Study ($A$) & Kitchen ($K$) & Garden ($G$) \\
Kitchen ($K$) & Garden ($G$) & Garden ($G$) \\
Garden ($G$) & Garden ($G$) & Garden ($G$) \\
\bottomrule
\end{tabular}
\end{center}
Hence Clue~1 forces $\rho(\text{Person A}) = A$ (Study). Clue~2 then evaluates $A \cdot (\text{Blue, then Red}) = G$, so $\rho(\text{Rollmops}) = G$ (Garden). Clue~3 reads $\rho(\text{Person B}) \in \text{Red}^{-1}(G) = \{K, G\}$. Clue~4 evaluates $\Eq(\text{Red}, \text{Red}\cdot\text{Blue}) = \{W, K, G\}$, eliminating $A$ for the Tabby.

\paragraph{Spatial coupling phase.}
Observe the two upper rows (Rows~1--2), which span only $A$ and $W$: Person~A occupies $A$, while the Rollmops is in $G$ (Rows~3--4) and Person~B is in $\{K, G\}$ (also Rows~3--4). Because every row must contain one figure, the remaining figure, the Tabby, must stand in Rows~1--2, hence in $A$ or $W$. Since Clue~4 excluded $A$, we obtain $\rho(\text{Tabby}) = W$ (Living Room)!
Now look at Columns~3--4 ($W$ and $G$): both the Tabby (in $W$) and the Rollmops (in $G$) occupy Columns~3--4, and Clue~4 states the Tabby is farther west than the Rollmops. Therefore $\operatorname{col}(\text{Tabby}) = 3$ and $\operatorname{col}(\text{Rollmops}) = 4$. In Column~4 within $G$ (Rows~3--4), Row~3 Col~4 is blocked by a plant, forcing $\text{Rollmops} = (4, 4)$ (the Garden bench).
With Row~4 taken, Person~B in $\{K, G\}$ cannot sit in Row~4; in Row~3, Col~4 is a plant and Col~3 is already filled by the Tabby, leaving $(3, 1)$ in the Kitchen (since $(3,2)$ is the table) as the sole open square for Person~B.
Finally, Column~1 is occupied by Person~B, so Person~A in the Study ($A$) must use Column~2: $(2,2)$ is a shelf, leaving $\text{Person A} = (1, 2)$ (the Study chair). With Row~1 occupied, the Tabby in $W \cap \text{Col}~3$ must stand at $(2, 3)$ (the Living Room rug).

\subsection{Comparison of Implemented Semidoku Cases}

Table~\ref{tab:cases} summarizes all four Semidoku puzzles in the collection. Remarkably, while the spatial dimensions grow from $3 \times 3$ to $6 \times 6$ and room partitions shift from $2 \times 2$ blocks to unequal rectangles ($2\times 2, 2\times 3, 3\times 2, 3\times 3$ in Case~10), all four cases (the tutorial and all three full puzzles) share the $m=4$ Catalan chain semigroup $S_4$ of order $13$.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcll>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
\textbf{Puzzle (Case ID)} & \textbf{Grid} & \textbf{Chain ($R_1 \to R_2 \to R_3 \to R_4$)} & \textbf{Min.\ Zero Word} & \textbf{Key Algebraic Features Used} \\
\midrule
Tutorial (\emph{Schnittchen}) & $3 \times 3$ & $W \xrightarrow{G} A \xrightarrow{B} K \xrightarrow{R} G$ & $G \cdot B \cdot R$ & Separation $\Eq^c$, dual constraint, equalizer \\
Case 8 (\emph{Rollmops}) & $4 \times 4$ & $W \xrightarrow{G} A \xrightarrow{B} K \xrightarrow{R} G$ & $G \cdot B \cdot R$ & Non-commutativity, action, $\Eq$, zero note \\
Case 9 (\emph{Kontorhaus}) & $6 \times 6$ & $W \xrightarrow{R} A \xrightarrow{B} K \xrightarrow{G} G$ & $R \cdot B \cdot G$ & Single-generator equalizer $\Eq(R,G)$, preimages \\
Case 10 (\emph{Kaffeehaus}) & $5 \times 5$ & $E \xrightarrow{R} K \xrightarrow{B} T \xrightarrow{G} G$ & $R \cdot B \cdot G$ & Source singleton via $BG$, nested $\Eq$ split \\
\bottomrule
\end{tabular}
\caption{Overview of Semidoku puzzles in Bentzdoku ($G=\text{Green}$, $B=\text{Blue}$, $R=\text{Red}$). Note the role of non-invertibility in Case~10: Person~C's clue ``\emph{Blue, then Green} leads to Entrance Area ($E$)'' acts as a singleton detector because $E$ has in-degree $0$.}
\label{tab:cases}
\end{table}

\section{Puzzle Design and Uniqueness Principles}\label{sec:design}

Designing a rewarding Semidoku puzzle requires balancing two competing failure modes:

\begin{enumerate}[label=\textbf{(\arabic*)}]
  \item \emph{Over-determination by furniture:} If a $6 \times 6$ board places only one open square of a given furniture type in each room, algebraic clues become decorative once furniture clues resolve the board. Conversely, placing multiple chairs, rugs, or benches across rooms ensures players must deduce room membership algebraically before spatial elimination can finish.
  \item \emph{Trivialization via sink bias:} Because $g_1\cdots g_{m-1}$ collapses every room into $R_m$, random long words in $S_m$ overwhelmingly produce constant maps or wide preimages $\{R_{m-1}, R_m\}$. Rich clues therefore deliberately use short words of length $1$--$3$ near the boundary of commutation: adjacent pairs $g_i g_{i+1}$ vs.\ $g_{i+1} g_i$ (Proposition~\ref{prop:noncomm}), non-adjacent commuting pairs (which can mask traps if a solver forgets to test all rooms), and equalizers $\Eq(u, v)$ yielding $2$- or $3$-room sets that split cleanly across row/column bands.
\end{enumerate}

Programmatically, uniqueness of any candidate puzzle is easy to certify by backtracking over valid figure-to-square assignments (choosing row and column bijections $P \to [n]$, at most $(n!)^2$ pairs before constraint pruning) filtered by open squares $\mathcal{V}$, spatial inequalities, and the exact evaluation of the clue predicates over $S_m$. Because $n \le 6$ in the current series (giving $6! = 720$ rook boards and at most $6!^2 = 518{,}400$ labelled assignments, heavily pruned at each row), exhaustive solver verification runs in milliseconds and confirms both solution uniqueness and clue irredundancy (for Case~8, dropping any single clue predicate raises the solution count from $1$ to $3$--$9$).

\section{Pedagogical Reflections: Abstract Algebra Without Prerequisites}\label{sec:pedagogy}

Introductory mathematics outreach often struggles with the gap between concrete arithmetic and axiomatic structures. Group theory is traditionally introduced via geometric symmetries (dihedral groups of polygons) or modular clock arithmetic, while transformation semigroups rarely appear before upper-level theoretical computer science or abstract algebra courses.

Semidoku lowers that threshold using three instructional design choices implemented in Bentzdoku's dedicated interactive Semidoku tutorial:

\begin{itemize}[leftmargin=*]
  \item \textbf{Concrete execution before naming:} Players begin by toggling colour mechanisms on an interactive 4-room house simulator and filling in a 4-row destination table (Start $\to$ Step~1 $\to$ Step~2) across all rooms. Every clue reduces to reading and comparing columns of that table.
  \item \textbf{Zero-jargon rules, optional bonus theory:} All rules and hints deliberately avoid formal symbols. Only after a puzzle (or interactive step) is completed does an italicized \emph{Bonus Note} reveal that closure, associativity, failure of commutativity, irreversibility, and absorbing ``zero elements'' are precisely the axioms and hallmarks of a finite semigroup.
  \item \textbf{Tactile narrative metaphors on a single floor plan:} Encoding transformations as a cat flap or a laundry chute keeps all reasoning on one board while making non-invertibility intuitively obvious (nobody asks why a laundry chute lacks an ``undo'' button).
\end{itemize}

This ``smuggled algebra'' pattern adapts well to undergraduate discrete mathematics warm-ups and math circles: students compute equalizers $\Eq(u,v)$, discover $uv \neq vu$ experimentally, and observe that every long composition eventually stabilizes at the constant map $z$, preparing them for formal definitions of semigroups, automata synchronization, and Green's relations~\cite{Howie1995,GanyushkinMazorchuk2009}.

\section{Open Problems and Future Directions}\label{sec:open}

While the $m=4$ directed chain already creates crisp puzzles, moving beyond acyclic chains opens enticing mathematical and design questions:

\begin{enumerate}[label=\textbf{Problem \arabic*.}, leftmargin=*, itemsep=4pt]
  \item \textbf{Non-chain mechanism graphs:} What finite transformation semigroups produce the richest puzzle clue spectra when mechanisms form a directed cycle ($R_1 \to R_2 \to \dots \to R_m \to R_1$, generating subsemigroups of $\mathcal{T}_m$ under single-room triggers $\tau_{i \to i+1}$), a diamond DAG, or a graph with two distinct sinks? For the $m$-room directed cycle $\langle \tau_{1\to 2}, \dots, \tau_{m\to 1}\rangle \subseteq \mathcal{T}_m$, the generated digraph semigroup~\cite{EastGadouleauMitchell2019} is precisely the singular ideal $\operatorname{Sing}(\mathcal{OP}_m) = \mathcal{OP}_m \setminus C_m$ of the monoid $\mathcal{OP}_m$ of orientation-preserving transformations on $[m]$~\cite{CatarinoHiggins1999}, of exact order $m\binom{2m-1}{m-1} - m^2$, with $\mathcal{D}$-classes stratified by rank $r \in \{1,\dots,m-1\}$ and cyclic maximal subgroups $C_r$ (for $m=4$, order $124$: $48$ maps of rank $3$, $72$ of rank $2$, and $4$ of rank $1$, with $32$ idempotents and cyclic periods up to $3$). Beyond cycles, characterizing which general mechanism digraphs yield the most balanced equalizer and preimage clue spectra for human-playable puzzles remains open.
  \item \textbf{Synchronizing lengths vs.\ puzzle readability:} In an arbitrary deterministic finite automaton (or transformation semigroup on $m$ states), \v{C}ern\'y's conjecture~\cite{Cerny1964,Volkov2008} posits a minimum synchronizing word length of at most $(m-1)^2$. Exhaustive enumeration over all $2^{12}-1 = 4095$ nonempty subsets of single-room triggers $\{\tau_{a\to b}\}$ on $m = 4$ rooms shows that every synchronizing subset already synchronizes in length at most $3$. Reaching synchronizing lengths $4$--$9$ on $m=4$ therefore requires multi-room or cyclic generators alongside a non-uniform-kernel collapse $\tau_{a\to b}$ (for example, pairing the $4$-cycle permutation $(1\,2\,3\,4)$ with $\tau_{4\to 1}$ yields an order-$128$ semigroup attaining the \v{C}ern\'y bound $(4-1)^2 = 9$, in the spirit of~\cite{AraujoBentzCameron2013,AraujoBentzCameronRoyleSchaefer2016}); designing playable puzzles that exploit such longer synchronizing paths without overburdening human solvers is an intriguing challenge.
  \item \textbf{Clue-set minimality:} Given a valid board $(\mathcal{V}, \rho, \pi)$, what is the minimum number of algebraic clues (with no extra spatial clues beyond rook placement) needed to uniquely determine $\pi$ for a given $n$ and $m$? How does the answer change if only equalizers $\Eq(u,v)$ and preimages $u^{-1}(Y)$ are permitted?
  \item \textbf{Computational complexity:} Determine the computational complexity of deciding Semidoku satisfiability when clue words have bounded length over an arbitrary mechanism set $\Gamma$. Note that unobstructed rook placement on $\mathcal{V}$ alone reduces to bipartite matching in $\mathbf{P}$, whereas algebraic and spatial clues couple figures globally across rows, columns, and rooms.
  \item \textbf{Square-level and two-floor transitions:} Returning to the author's initial 3D chess inspiration, one may ask what happens when elementary transfer mechanisms act directly on open squares $\mathcal{V}$ or across coupled two-dimensional floors $\mathcal{V} \times \{1, 2\}$, and which such transformation semigroups remain playable without overburdening human solvers.
\end{enumerate}

\section*{AI Disclaimer and Provenance Statement}
The \emph{Bentzdoku} and \emph{Semidoku} puzzle concepts, game mechanics, mathematical formulation, clue designs, and pedagogical reflections in this article originate with the author. Large-language-model tools were used under the author's direction to help communicate the ideas in her mind using appropriate formal mathematical and semigroup-theoretic notation, as well as to assist with manuscript drafting, LaTeX formatting, bibliographic cross-checking, and generating computational verification scripts for finite transformation semigroups and puzzle uniqueness. All mathematical statements, proofs, historical attributions, and references were reviewed and verified by the author, who understands the complete contents of the paper and assumes sole responsibility for its accuracy.

\end{document}